\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm}
\newtheorem*{conjecture}{Conjecture}
\title{Mingxuan Wu's Double-Offset Critical Reversal Conjecture}
\author{Mingxuan Wu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We state a conjecture on the relative success of two rules for predicting
the next prime. The conjecture puts the asymptotic crossover at
$\log X=2q^2$, where $q$ is the least prime not used in the sieve.
\end{abstract}

For an odd prime $q$, put $W_q=\prod_{\ell<q,\,\ell\text{ prime}}\ell$.
For each prime $p>q$, write $p^+$ for the least prime greater than $p$ and set
\[
 a_q(p)=\min\{h=1,2,\ldots:\ \gcd(p+h,W_q)=1\}.
\]
For a real number $X>0$, consider only the primes $p>q$ in $[X,2X)$
for which $a_q(p)<2q$ and $\gcd(p+2q,W_q)=1$. Rule A predicts
$p+a_q(p)$, while Rule B predicts $p+2q$. A prediction counts as a
hit only if it equals $p^+$. Let $D(X,q)$ denote the number of B hits
minus the number of A hits on these eligible primes.

\begin{conjecture}
For every fixed real $c>0$ with $c\ne 2$, there exists $Q(c)$ such that
for every odd prime $q>Q(c)$,
\[
 (c-2)D\!\left(\exp(cq^2),q\right)>0.
\]
\end{conjecture}

Thus A is conjectured to win when $0<c<2$, and B when $c>2$.
No claim is made at $c=2$. This note states an open conjecture;
it presents neither a proof nor computational results.

\smallskip
\noindent\textit{AI disclosure.} The conjecture was developed in discussions
with OpenAI ChatGPT. This English statement was drafted with ChatGPT.
\end{document}